\documentclass{amsart}
\calclayout
\usepackage{amssymb}
\usepackage[hidelinks,pdfusetitle]{hyperref}

\title[Sun's weight-five analogue of Zeilberger's series]{An integral proof
  of Sun's conjecture on a weight-five analogue of Zeilberger's series}

 \author{Linhao Wang}
 \address{Zhejiang University, Hangzhou, China}
 \email{temultiple@zju.edu.cn}


\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\expect}{\mathbb{E}}
\newcommand{\Beta}{\mathrm{B}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\Li}{\operatorname{Li}_2}
\DeclareMathOperator{\Div}{div}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\A}{\mathcal A}
\newcommand{\av}[1]{\left\langle #1\right\rangle}
\DeclareMathOperator{\sw}{Sym}

\begin{document}

\begin{abstract}
We prove Zhi-Wei Sun's conjecture that
\[
 \sum_{n\ge1}\frac{21n-8}{n^3\binom{2n}{n}^3}
 \left(H_{2n-1}^{(3)}+\frac{43}{8}H_{n-1}^{(3)}\right)
 =\frac{711}{28}\zeta(5)-\frac{29}{14}\pi^2\zeta(3).
\]
An identity of Wei and Xu reduces the problem to a weighted sum of
tails of Zeilberger's series for $\zeta(2)$ with a diagonal correction.
Using a divergence identity and the reflection
$(x,y,z)\mapsto(1-x,z,y)$, we write the corrected sum as a telescoping
series of logarithmic triple integrals.
Shifting the initial point from $1$ to $1/2$ recovers Ramanujan's
series for $16/\pi$ and, with a second identity of Wei and Xu, gives
another proof of Sun's Conjecture~38(i). Varying the beta parameters
yields two identities of weight six and one of weight eight.
\end{abstract}

\maketitle

\section{Sun's conjecture and the tail of Zeilberger's series}
Write $H_j^{(r)}=\sum_{i=1}^j i^{-r}$, $H_j=H_j^{(1)}$ and $H_0^{(r)}=0$.
Our main result is the following identity proposed by Sun.

\begin{theorem}[Sun's Conjecture~18(i) {\cite[Eq.~(43)]{Sun}}]\label{main}
We have
\begin{equation}\label{sun}
 \sum_{n\ge1}\frac{21n-8}{n^3\binom{2n}{n}^3}
 \left(H_{2n-1}^{(3)}+\frac{43}{8}H_{n-1}^{(3)}\right)
 =\frac{711}{28}\zeta(5)-\frac{29}{14}\pi^2\zeta(3).
\end{equation}
\end{theorem}

We express multiple zeta values in terms of the constants in
Au's level-one tables \cite[Section~5.3]{AuTables}.
In this notation the identity of Wei and Xu
\cite[Theorem~1.3, Eq.~(1.8)]{WX} reads
\begin{equation}\label{tval}
 \sum_{n\ge1}
 \frac{(21n-8)\bigl(H_{2n-1}^{(3)}+2H_{n-1}^{(3)}\bigr)-27/(8n^2)}
      {n^3\binom{2n}{n}^3}
 =-\frac92\zeta(5)+\frac12\pi^2\zeta(3).
\end{equation}
By \eqref{tval}, Sun's identity \eqref{sun} is equivalent to
\begin{equation}\label{xval}
 S:=\sum_{n\ge1}
 \frac{(21n-8)H_{n-1}^{(3)}+1/n^2}{n^3\binom{2n}{n}^3}
 =\frac{62}{7}\zeta(5)-\frac{16}{21}\pi^2\zeta(3).
\end{equation}

The latter identity was also proposed by Sun
\cite[Conjecture~6.2(i), Eq.~(6.2)]{SunSeries}.
Expanding $H_{j-1}^{(3)}$ and interchanging the sums gives
\[
 \sum_{j\ge1}\frac{(21j-8)H_{j-1}^{(3)}}{j^3\binom{2j}{j}^3}
 =\sum_{n\ge1}\frac1{n^3}\sum_{j>n}\frac{21j-8}{j^3\binom{2j}{j}^3}.
\]

The inner sum is a tail of Zeilberger's series for $\pi^2/6$
\cite{HP,Z}. We first identify the difference we need, leaving
its overall factor undetermined.

\subsection{The tail and its missing diagonal}
Euler's beta integral gives
$\Beta(n,n)=2/\bigl(n\binom{2n}{n}\bigr)$, so the inverse cube
suggests three beta factors. At $n=1$ the full sum is
$\int_{[0,1]^2}(1-xy)^{-1}\dd x\dd y=\pi^2/6$.
We adjoin a third integration and weight the cube by $P^{n-1}$, where
\[
 P=x(1-x)y(1-y)z(1-z),\qquad d_y=1-xy.
\]
Write $\Delta_n f_n=f_n-f_{n+1}$. Section~\ref{logsect} will give
the prefactor $2n-1$ and the identity
\begin{equation}\label{tail}
 A_n=(2n-1)\int_{[0,1]^3}\frac{P^{n-1}}{d_y}\dd x\dd y\dd z,\qquad
 \Delta_n A_n=\frac{21n-8}{8}\Beta(n,n)^3.
\end{equation}
As $P\le1/64$, $A_n\to0$. Thus $A_{n+1}$ is exactly the inner
tail above. Expanding $1/d_y$ in powers of $xy$ also gives
\[
 A_{n+1}=(2n+1)\Beta(n+1,n+1)\sum_{j>n}\Beta(j,n+1)^2
 =\frac1{\binom{2n}{n}}\sum_{j>n}\frac1{j^2\binom{j+n}{n}^2}.
\]
The correction term in \eqref{xval} fills the missing diagonal $j=n$.
Thus
\[
 S=\sum_{j\ge n\ge1}\frac1{n^3j^2\binom{2n}{n}\binom{j+n}{n}^2}.
\]
We seek an integral $F_n\to0$ whose difference sums one row at a time,
\[
 \Delta_n F_n=\frac{c}{n^3}\left(A_{n+1}+\frac n8\Beta(n,n)^3\right)
\]
for some nonzero constant $c$. Then $S=F_1/c$.

\section{Constructing the logarithmic integral}\label{logsect}
\subsection{The reflected logarithm}
The first difference must retain the tail $A_{n+1}$ and supply
the factor $1/n^3$.
The elementary moment formula
\[
 \frac{\int_0^1 t^{n-1}(-\log t)^3\dd t}
      {\int_0^1 t^{n-1}\dd t}=\frac{6}{n^3}
\]
suggests trying three logarithms. If we vary only the endpoint
powers of $y$ and $z$ in \eqref{tail}, the $z$ integral factors
out. The difference identity below then removes the only pole
$1/d_y$, leaving no copy of the tail.

Instead we use the symmetry of $P$ under
\[
 (x,y,z)\longmapsto(1-x,z,y).
\]
It exchanges $d_y$ with $d_z=1-(1-x)z$. We want a factor whose
gradient introduces a simple pole at $d_z=0$, so that reflection
can turn it back into the pole of the tail. This suggests
\[
 f=\log d_z,\qquad x(1-x)\partial_x f=x\left(\frac1{d_z}-1\right).
\]
This accounts for one logarithm and couples $z$ to $x$.
For the other two we vary the endpoint powers of $y$ and $z$
independently. Reflection suggests using the same direction in
both variables. Taking one derivative in each variable then gives
one logarithm from each endpoint deformation.

\subsection{Varying the endpoint powers}
We leave the direction open. For a real number $\alpha$ write
\[
 k_\alpha(t)=\log(1-t)+\alpha\log t,\qquad
 e^{a k_\alpha(t)}=t^{\alpha a}(1-t)^a.
\]
We allow real $n>1/2$ for the shift in Section~\ref{extensions}.
For $a,b$ near zero, the density $P^{n-1}e^{a k_\alpha(y)+b k_\alpha(z)}$
gives $x,y,z$ the respective beta parameters
\[
 (n,n),\qquad (n+\alpha a,n+a),\qquad (n+\alpha b,n+b).
\]

We seek a divergence that cancels the pole of the first difference.
To avoid a double pole, we impose $yV_x+xV_y=xy\,d_y$.
The two decompositions
\[
 1-xy=(1-x)+x(1-y)=(1-y)+y(1-x)
\]
suggest the family
\[
 V_x=x(1-x)\bigl(\theta+(1-\theta)y\bigr),\qquad
 V_y=y(1-y)\bigl(1-\theta+\theta x\bigr).
\]
With respect to this density, the divergence of $(V_x,V_y)/d_y$
has denominator $d_y$ and numerator
\[
 n(1-2x)\bigl(\theta+(1-\theta)y\bigr)
 +\bigl((n+\alpha a)(1-y)-(n+a)y\bigr)(1-\theta+\theta x)+xy .
\]
The shift $n\mapsto n+1$ introduces $P$, so we seek $V_z=P Q(z)$.
On $xy=1$ the factor $x(1-x)y(1-y)$ becomes $2-x-1/x$.
Thus the coefficients of $x$ and $1/x$ in the numerator at $y=1/x$
must agree,
\[
 (n-\alpha a)\theta=\bigl(n+(\alpha+1)a\bigr)(1-\theta),
 \qquad \theta=\frac{n+(\alpha+1)a}{2n+a}.
\]
At $x=y=1$ the numerator is $-(2n+a-1)$, which fixes the prefactor.

Take $Q$ affine. The weighted $z$ derivative of $P Q(z)$ is
the product of $x(1-x)y(1-y)$ and the quadratic
\[
 z(1-z)Q'(z)+\bigl((n+\alpha b)(1-z)-(n+b)z\bigr)Q(z).
\]
At both endpoints this quadratic must equal $-(n-\alpha a)\theta$
to cancel the term in $x(1-x)y(1-y)$. This determines
\[
 Q(z)=(n-\alpha a)\theta
       \left(\frac{z}{n+b}-\frac{1-z}{n+\alpha b}\right).
\]
The remaining term is proportional to $P$. To match it with the
shifted density, the beta recurrence suggests the normalization
\[
 D_n=\frac{\Beta(n-\alpha a,n+(\alpha+1)a)}{\Beta(n+\alpha b,n+b)}
      P^{n-1}e^{a k_\alpha(y)+b k_\alpha(z)}.
\]
Indeed,
\[
 (2n+a+1)D_{n+1}=\bigl(2n+(\alpha+1)b+1\bigr)Q'P D_n.
\]
The denominator in $D_n$ normalizes the $z$ integral, so the total
mass is independent of $b$.

\subsection{The integral difference identity}
Write
\[
 \mathcal I_n(f)=(2n+a-1)\int_{[0,1]^3}\frac{D_n}{d_y}f\dd x\dd y\dd z .
\]
The following identity plays the role of a Wilf--Zeilberger (WZ)
pair, with integration by parts in place of the second summation.

\begin{lemma}\label{div}
For $f=1$ or $f=\log d_z$,
\begin{equation}\label{weighted}
 \Delta_n\mathcal I_n(f)=
 \int_{[0,1]^3} D_n\left(R(x,y)f+
   \frac{\mathbf V\cdot\nabla f}{d_y}\right)\dd x\dd y\dd z ,
\end{equation}
where $R(x,y)=2n-1+\theta\bigl(n+a+(n-\alpha a)(1-x)(1-y)\bigr)$.
\end{lemma}

\begin{proof}
The pointwise identity behind \eqref{weighted} is
\begin{equation}\label{div0}
 \Delta_n\left(\frac{(2n+a-1)D_n}{d_y}\right)
 +\Div\left(\frac{D_n\mathbf V}{d_y}\right)=D_n R(x,y).
\end{equation}
Indeed, the numerator of the weighted $x,y$ divergence computed
above is now
\[
 d_yR(x,y)-(2n+a-1)+(n-\alpha a)\theta\,x(1-x)y(1-y).
\]
The weighted $z$ derivative cancels the last term and supplies
$(2n+a+1)D_{n+1}/D_n$, proving \eqref{div0}.

Integration by parts against $f$ gives \eqref{weighted}.
Take $a,b$ close enough to zero that the beta parameters have
positive real parts and $2n+\Re a,2n+\Re b>1$.
Each component of $\mathbf V$ vanishes at the corresponding
endpoints. Since $d_y\asymp (1-x)+(1-y)$, the flux on
$(1-x)+(1-y)=\varepsilon$ is $O(\varepsilon^{2n+\Re a-1})$.
On $x+1-z=\varepsilon$ it is
$O(\varepsilon^{2n+\Re b}|\log\varepsilon|)$.
Also $d_y+d_z\ge1$, so $1/(d_y d_z)\le1/d_y+1/d_z$.
These bounds remain integrable with fixed powers of endpoint
logarithms and justify differentiation under the integral sign.
\end{proof}

Let $\expect_{a,b}$ denote expectation under the density $D_n/W_n(a)$, where
\[
 W_n(a)=\int_{[0,1]^3} D_n\dd x\dd y\dd z
       =\Beta(n,n)\Beta(n+\alpha a,n+a)\Beta(n-\alpha a,n+(\alpha+1)a).
\]
At $a=b=0$, taking $f=1$ in \eqref{weighted} gives \eqref{tail},
since $D_n=P^{n-1}$ and $\expect_{0,0}[R]=(21n-8)/8$.
In fact, $\mathcal I_n(1)$ is independent of $b$, since the $z$
integral cancels the denominator in $D_n$. Its mixed derivative
is therefore zero. Inserting $\log d_z$ couples $z$ to $x$ and
prevents this cancellation.

\subsection{Choosing the direction by cancellation}
Take $f=\log d_z$. To avoid an extra logarithmic integral on the
right of \eqref{weighted}, first average $R$ over $y$, since
$\log d_z$ is independent of $y$. The result is affine in $x$,
\[
 \expect_y[R(x,y)]=2n-1+\theta(n+a)\left(1+\frac{(n-\alpha a)(1-x)}{2n+(\alpha+1)a}\right).
\]
We want its first variation to have mean zero in $x$, so it is
odd under $x\mapsto1-x$. The identity
$\partial_x\bigl(x(1-x)P^{n-1}\bigr)=n(1-2x)P^{n-1}$ then allows integration by parts.
The derivative of $\log d_z$ recovers a simple pole.

Differentiating the preceding formula gives
\[
 \left.\partial_a\expect_y[R(x,y)]\right|_{a=0}
 =\frac7{16}(\alpha+2)+\frac{2-\alpha}{16}(1-2x).
\]
Since the mean of $x$ is $1/2$, the required condition is
\[
 \frac7{16}(\alpha+2)=0,\qquad\text{hence}\qquad \alpha=-2.
\]
This same choice removes the first variation of the mass.
In fact, with $\psi=\Gamma'/\Gamma$ and
$h_n=\psi(2n)-\psi(n)$, logarithmic differentiation gives
\[
 \frac{W_n'(0)}{W_n(0)}=-(\alpha+2)h_n .
\]
The integrand in the resulting average is $(1-2x)\log d_z/4$.

\subsection{Extracting the two remaining logarithms}
From now on $\alpha=-2$, so $\theta=(n-a)/(2n+a)$. For positive integers $n$ we have
\[
 k(t):=k_{-2}(t)=\log(1-t)-2\log t,\qquad
 h_n=H_{2n-1}-H_{n-1}.
\]
The two beta factors in $D_n$ depend separately on $a$ and $b$.
At the origin the logarithmic derivative of their ratio in either
variable is $-h_n$. Equivalently, $h_n$ is the mean of $k(t)$ for
a beta variable with parameters $(n,n)$. The derivatives therefore
insert the centered factors $k(y)-h_n$ and $k(z)-h_n$.
The $a$ derivative also acts on $2n+a-1$. Writing $[ab]$ for the
mixed coefficient at the origin, we obtain
\[
 [ab]\bigl((2n+a-1)D_n\bigr)
 =P^{n-1}\bigl[(2n-1)(k(y)-h_n)+1\bigr](k(z)-h_n).
\]
This gives our candidate $F_n=[ab]\mathcal I_n(\log d_z)$ explicitly,
\begin{equation}\label{F}
 F_n=\int_{[0,1]^3}\frac{P^{n-1}}{1-xy}
 \bigl[(2n-1)(k(y)-h_n)+1\bigr]
 (k(z)-h_n)\log\bigl(1-(1-x)z\bigr)\dd x\dd y\dd z .
\end{equation}

\section{The first difference}\label{differenceSection}
\begin{lemma}\label{difference}
For real $n>1/2$ we have
\begin{equation}\label{realdiff}
 F_n-F_{n+1}=\frac7{2n^3}\left(A_{n+1}+\frac n8\Beta(n,n)^3\right).
\end{equation}
In particular, for positive integers $n$,
\begin{equation}\label{diff}
 F_n-F_{n+1}=\frac72\left[
  \frac1{n^3}\sum_{j>n}\frac{21j-8}{j^3\binom{2j}{j}^3}
  +\frac1{n^5\binom{2n}{n}^3}\right].
\end{equation}
\end{lemma}
\begin{proof}
The reflection $(x,y,z)\mapsto(1-x,z,y)$ interchanges
\[
 Y=\frac{(1-x)y}{1-xy},\qquad Z=\frac{xz}{1-(1-x)z}
\]
and swaps $a,b$ in the normalized measure defining $\expect_{a,b}$.
It therefore preserves the mixed coefficient $[ab]$.
We work modulo $a^2$ and $b^2$ and show that both terms in
\eqref{weighted} reduce to $[a]\expect_{a,0}[xY]$.

\medskip\noindent
\textit{A vanishing first variation.}
With $f=1$ in \eqref{weighted}, the choice $\alpha=-2$ gives
$[a]\Delta_n\mathcal I_n(1)=0$, since $W_n'(0)=0$ and $1-2x$
has mean zero. Thus $[a]\mathcal I_n(1)=0$ by decay under repeated
unit shifts. Indeed, the differentiated integrand at the origin is
$P^{n-1}[(2n-1)(k(y)-h_n)+1]/d_y$, with $h_n$ bounded and $P\le1/64$.

Since $(1-x)(y-Y)=x(1-x)y(1-y)/d_y$, the beta recurrence in
Section~\ref{logsect} gives
\begin{equation}\label{zero}
 (n+2a)\theta\,\expect_{a,0}[(1-x)(y-Y)]
 =\frac{\mathcal I_{n+1}(1)}{W_n(a)}.
\end{equation}
The right side has zero first variation. Since $z$ is independent
of $x,y$ and $Q(z)/((n+2a)\theta)$ is independent of $a$,
the average of $(1-x)(y-Y)Q(z)f(z)$ has zero mixed coefficient
for any polynomial $f$ independent of $a$. The same holds with
$Q'$ in place of $Q(z)$.

\medskip\noindent
\textit{Reduction by reflection.}
Take $f=\log d_z$ in \eqref{weighted} and use the normalized measure.
Averaging over $y$ as in Section~\ref{logsect}, integrating by parts in
$x$ and reflecting give
\begin{equation}\label{logpart}
 [ab]\expect_{a,b}[R\log d_z]
 =\tfrac14[b]\expect_{0,b}[(1-2x)\log d_z]
 =-\frac1{4n}[a]\expect_{a,0}[xY].
\end{equation}
For the rational term use $(1-x)z(1-z)/d_z=z-Z$ to write
\[
 \frac{\mathbf V\cdot\nabla\log d_z}{d_y}
 =\bigl(Y+(1-x)\theta(1-Y)\bigr)Z
   +(1-x)(y-Y)(Z-z)Q(z).
\]
Since $Q$ is affine and $(1-x)zZ=Z-xz$, we have
\[
 (1-x)(Z-z)Q(z)
 =\bigl(Q(1)-xQ(0)\bigr)Z-(2x-1)zQ'-(1-x)z\bigl(Q'+Q(z)\bigr).
\]
By \eqref{zero}, the last term paired with $y-Y$ makes no contribution.
The coefficient of $YZ$ is now
\[
 1-(1-x)\theta-Q(1)+xQ(0)
 \equiv(1-2x)\left(\frac{a+b}{2n}+\frac{ab}{4n^2}\right).
\]
Reflection changes the sign of this coefficient and fixes $YZ$.
Hence the term in $YZ$ contributes nothing to $[ab]$.

The remaining terms are
\[
 \bigl((1-x)\theta+(Q(1)-xQ(0))y\bigr)Z+(2x-1)Q'(Y-y)z .
\]
Average the first term over $y$ and reflect it. Average the second
over $z$ and use $\expect_x[2x-1]=0$. With $Q'\expect_z[z]=Q(1)$
and $(n+2a)\theta\equiv(2n+a)/4$, the coefficient of $Y$ is
\[
 x\frac{n-b}{2n+b}
 +\frac{n-b}{4}\left(\frac1{n+a}+\frac{1-x}{n-2a}\right)
 +(2x-1)\frac{2n+a}{4(n+b)}
 \equiv x\left(\frac54-\frac{3b}{2n}\right).
\]
The rational term therefore contributes $-3[a]\expect_{a,0}[xY]/(2n)$.

\medskip\noindent
\textit{The remaining integral.}
Return to the $x,y$ divergence in Section~\ref{logsect} before
fixing $\theta$. For $\theta=1$ the numerator is
$(2n-a-1)d_y+(n+2a)(1-x)-(2n+a-1)$. Integrating and using
$(1-x)/d_y=1-x+xY$ gives
\[
 (n+2a)\expect_{a,0}[xY]
 =\frac{\mathcal I_n(1)}{W_n(a)}-\frac{5n-2}{2}.
\]
The right side has zero first variation. Since $W_n'(0)=0$,
we obtain from \eqref{logpart} and the rational term
\[
 \Delta_n F_n=-\frac{7W_n(0)}{4n}[a]\expect_{a,0}[xY]
 =\frac7{2n^3}\left(A_n-\frac{5n-2}{2}\Beta(n,n)^3\right).
\]
Now \eqref{tail} gives \eqref{realdiff} and \eqref{diff}.
\end{proof}

\section{The initial value and the series evaluation}\label{initial}
\begin{lemma}\label{init}
The initial value of \eqref{F} is
\begin{equation}\label{first}
 F_1=31\zeta(5)-\frac83\pi^2\zeta(3).
\end{equation}
\end{lemma}
\begin{proof}
At $n=1$ we have $h_1=1$. For fixed $0<x<1$, expand $1/(1-xy)$
and $\log(1-(1-x)z)$ in \eqref{F} and integrate term by term in
$y$ and $z$. The identities
\[
 \int_0^1 x^{j-1}k(x)\dd x=\frac{2}{j^2}-\frac{H_j}{j},
 \qquad
 \sum_{j\ge1}\frac{H_j}{j}x^j=\Li(x)+\tfrac12\log^2(1-x),
\]
where $\Li(x)=\sum_{j\ge1}x^j/j^2$, give
\begin{equation}\label{onevar}
 F_1=\int_0^1
 \left(\Li(x)-\tfrac12\log^2(1-x)\right)
 \left(\frac{2\Li(1-x)-1}{x}
       +\frac{\Li(1-x)-\tfrac12\log^2 x}{1-x}\right)\dd x .
\end{equation}
The term coming from $-1/x$ integrates to zero, since
\[
 \int_0^1\Li(x)\frac{\dd x}{x}
 =\frac12\int_0^1\log^2(1-x)\frac{\dd x}{x}=\zeta(3).
\]
For the remaining terms we use Au's iterated-integral method
\cite[Example~3.6 and Theorem~3.8]{AuInt}. Here reflection converts
each factor at $1-x$ to an integral from $x$ to $1$. Joining it at
$x$ to the integral from $0$ to $x$ uses only $\dd x/x$ and
$\dd x/(1-x)$. Thus no conjecture on other arguments is required.
In the order of the two fractions in \eqref{onevar} the values are
\[
 20\zeta(5)-\frac53\pi^2\zeta(3),\qquad
 11\zeta(5)-\pi^2\zeta(3).
\]
Their sum gives \eqref{first}. The short reduction is recorded
in Appendix~\ref{sec:mzv}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
We have $P\le1/64$ and $h_n$ is bounded. Using the integrable
majorants from Section~\ref{logsect} in \eqref{F} gives
$F_n=O(n\,64^{-n})$. Summing \eqref{diff} and reversing the order
of summation yields
\[
 \frac27 F_1=
 \sum_{j\ge1}\frac{21j-8}{j^3\binom{2j}{j}^3}
 \sum_{1\le n<j}\frac1{n^3}
 +\sum_{n\ge1}\frac{1}{n^5\binom{2n}{n}^3}=S .
\]
It follows from \eqref{first} that
\[
 S=\frac27\left(31\zeta(5)-\frac83\pi^2\zeta(3)\right)
  =\frac{62}{7}\zeta(5)-\frac{16}{21}\pi^2\zeta(3).
\]
This proves \eqref{xval}, hence \eqref{sun} by \eqref{tval}.
\end{proof}

\section{Examples from a continuous shift}\label{extensions}

The divergence identity \eqref{div0} shifts the exponent by one.
Its starting value need not be an integer. We show how moving this
value from $1$ to $1/2$ turns the inverse cubes in Theorem~\ref{main}
into cubes of central binomial coefficients.

\subsection{Moving the starting point}
For $s>1/2$, summing \eqref{tail} and \eqref{realdiff} over
$n=s,s+1,\ldots$ gives
\begin{align}
 A_s&=\sum_{k\ge0}\frac{\Beta(s+k,s+k)^3}{8}
                  \bigl(21(s+k)-8\bigr),\label{shiftA}\\
 \frac{2F_s}{7}
 &=\sum_{k\ge0}\frac{\Beta(s+k,s+k)^3}{8}
 \left[\bigl(21(s+k)-8\bigr)\sum_{j=0}^{k-1}\frac1{(s+j)^3}
                  +\frac1{(s+k)^2}\right].\label{shiftF}
\end{align}
Indeed, the term $A_{s+j+1}$ in \eqref{realdiff} contains exactly
the terms $k>j$ of \eqref{shiftA}. Reversing the order of summation
gives the finite sum in \eqref{shiftF}, empty for $k=0$.
The bound $P\le1/64$ gives exponential decay of both integrals.
The series converge uniformly for $1/2\le s\le1$ by
$\Beta(s+k,s+k)\le \pi\,4^{-k}$.

At $s=1$ we recover Zeilberger's series and \eqref{xval}.
Compare the two endpoint weights,
\[
 \Beta(k+1,k+1)=\frac{1}{(2k+1)\binom{2k}{k}},
 \qquad
 \Beta(k+\tfrac12,k+\tfrac12)=\frac{\pi}{16^k}\binom{2k}{k}.
\]
We evaluate the two limiting integrals separately.

\subsection{The ordinary integral and Ramanujan's series}
The factor $2s-1$ in $A_s$ tends to zero while its integral
diverges. To take the limit, use the last divergence calculation
of Section~\ref{differenceSection} at $a=0$ with $n=s$. It gives
\[
 A_s=(2s-1)\Beta(s,s)^3+
     s\int_{[0,1]^3} P^{s-1}\frac{1-x}{1-xy}\dd x\dd y\dd z .
\]
Since $0\le (1-x)/(1-xy)\le1$, dominated convergence applies.

The substitution $y=t^2/(1+t^2)$ gives
\begin{equation}\label{arcsine}
 \int_0^1\frac{\dd y}{(1-xy)\sqrt{y(1-y)}}=\frac{\pi}{\sqrt{1-x}}.
\end{equation}
The $y$ and $z$ integrals at $s=1/2$ therefore yield
\[
 \lim_{s\downarrow1/2}A_s=\frac{\pi^2}{2}\int_0^1\frac{\dd x}{\sqrt x}
 =\pi^2.
\]
Thus \eqref{shiftA} yields Ramanujan's formula
\cite[Remark~36]{Sun},
\begin{equation}\label{ram}
 \sum_{k\ge0}\frac{\binom{2k}{k}^3}{4096^k}(42k+5)=\frac{16}{\pi}.
\end{equation}

\subsection{The logarithmic integral and odd denominators}
In \eqref{F} the logarithm already cancels the singularity at
$x=y=1$. Indeed,
\[
 \frac{|\log d_z|}{d_y}\le
 \begin{cases}
 2|\log(1-z)|,&x\le1/2,\\
 2,&x>1/2.
 \end{cases}
\]
Hence we may set $s=1/2$ under the integral sign. The bracket
containing $k(y)$ becomes $1$, and $h_{1/2}=\psi(1)-\psi(1/2)=2\log2$.
Integrating in $y$ by \eqref{arcsine} and setting $r=1-x$ gives
\[
 F_{1/2}=\pi\int_0^1\frac{k(z)-2\log2}{\sqrt{z(1-z)}}
   \left(\int_0^1\frac{\log(1-rz)}{r\sqrt{1-r}}\dd r\right)\dd z.
\]
The inner integral vanishes at $z=0$. Its derivative, after the
substitution $t=\sqrt{1-r}$, is
\[
 -2\int_0^1\frac{\dd t}{1-z+zt^2}
 =-\frac{2\arcsin\sqrt z}{\sqrt{z(1-z)}}.
\]
Thus the inner integral is $-2\arcsin^2\sqrt z$.
With $z=\sin^2 t$ we get
\[
 F_{1/2}=-4\pi\int_0^{\pi/2}t^2
 \bigl(2\log(2\cos t)-4\log(2\sin t)\bigr)\dd t .
\]
The expression in parentheses has cosine series
$\sum_{j\ge1}(4-2(-1)^j)\cos(2jt)/j$, by expanding
$\log(1\pm e^{2it})$ and taking real parts. The series converges
in $L^2$, so we can integrate it against $t^2$. We obtain
\[
 \int_0^{\pi/2}t^2\cos(2jt)\dd t=\frac{\pi(-1)^j}{4j^2},
 \qquad
 F_{1/2}=\pi^2\sum_{j\ge1}\frac{2-4(-1)^j}{j^3}
        =5\pi^2\zeta(3).
\]
The limit of \eqref{shiftF} as $s\downarrow1/2$ gives a companion to \eqref{ram},
\begin{equation}\label{odd}
 \sum_{k\ge0}\frac{\binom{2k}{k}^3}{4096^k}
 \left[(42k+5)\sum_{j=0}^{k-1}\frac1{(2j+1)^3}
                 +\frac1{(2k+1)^2}\right]
 =\frac{20\zeta(3)}{7\pi}.
\end{equation}

\begin{samepage}
\subsection{A second identity of Sun}
The odd sum in \eqref{odd} is $H_{2k}^{(3)}-H_k^{(3)}/8$.
Wei and Xu \cite[Theorem~1.4, Eq.~(1.9)]{WX} proved
\[
 \sum_{k\ge0}\frac{\binom{2k}{k}^3}{4096^k}
 \left[(42k+5)\bigl(17H_{2k}^{(3)}-2H_k^{(3)}\bigr)
              -\frac{27}{(2k+1)^2}\right]
 =\frac{240\zeta(3)}{\pi}-128G ,
\]
where $G=\sum_{j\ge0}(-1)^j/(2j+1)^2$ is Catalan's constant.
Together with \eqref{odd}, this identity yields
\begin{equation}\label{sunhalf}
 \sum_{k\ge0}\frac{\binom{2k}{k}^3}{4096^k}(42k+5)
  \left(H_{2k}^{(3)}-\frac{43}{352}H_k^{(3)}\right)
 =\frac{555\zeta(3)}{77\pi}-\frac{32}{11}G .
\end{equation}
This is Sun's Conjecture~38(i) \cite[Eq.~(110)]{Sun}, proved by
Sun and Zhou \cite[Eq.~(1.31) and Section~3]{SZ} using modular forms.
Here the half-unit shift supplies \eqref{odd}, and the identity
of Wei and Xu eliminates the term in $(2k+1)^{-2}$.
\end{samepage}

\subsection{Higher weights}\label{higher}
The reflection in Lemma~\ref{difference} cancels the contribution
of the two poles to the mixed coefficient. At higher orders we keep
both poles and take one more difference. We give the integral
argument here. The appendices give the parameter
calculations, direction tables and exact coefficient checks.

\smallskip\noindent
\textit{Separating the poles.}
For $p,q$ near zero put
\[
 \rho_{p,q}(u)=\frac{\Gamma(1+p+q)}{\Gamma(1+p)\Gamma(1+q)}
                 u^p(1-u)^q.
\]
The benefit of this normalization is the finite product
\[
 \int_0^1[u(1-u)]^{n-1}\rho_{p,q}(u)\dd u
 =\frac{\prod_{r=1}^{n-1}(r+p)(r+q)}
        {\prod_{r=1}^{2n-1}(r+p+q)}.
\]
For a direction $\lambda=(a,b,c,d,e,f)$ consider
\[
 U_n(\lambda;t)=\int_{[0,1]^3}
 \frac{P^{n-1}\rho_{at,bt}(x)\rho_{ct,dt}(y)\rho_{et,ft}(z)}
      {d_y d_z}\dd x\dd y\dd z .
\]
The simple decomposition
\[
 \frac{1-P}{d_y d_z}
 =\frac{1+(1-x)yz}{d_y}+\frac{1+xyz}{d_z}-1-yz
\]
reduces $\Delta_n U_n$ to two integrals with one pole and ordinary
beta moments. The two integrals are interchanged by reflection,
with the corresponding permutation of parameters.

The order of summation matters here. In the difference at $m$, replace
each single pole by its tail, using the six-parameter version of
\eqref{div0} in Appendix~\ref{sec:one}. Collect the contributions
with outer beta moment at $n$. Thus every tail starting at $m+1$
contributes for $m<n$. Write $\widehat U_n$ for the resulting summand,
so that
\[
 U_1(\lambda;t)=\sum_{n\ge1}\widehat U_n(\lambda;t).
\]
In particular, $\widehat U_n$ need not equal $U_n-U_{n+1}$.
The finite products above give factors indexed by $1\le r<2n$,
with the numerator factors placed at $r=2m$. Selecting a term of
degree $i$ from a factor in $t/r$ introduces $r^{-i}$.
For instance, a single selection of order four at an even index
gives $H_{n-1}^{(4)}/16$. The exponential decay of the beta moments
justifies the rearrangement locally uniformly in $t$.

\pagebreak[2]
\smallskip\noindent
\textit{Weight six.}
For the eight directions and coefficients $c_\lambda$ in Table~1 of Appendix~\ref{sec:coeff}, the cubic coefficient reduces to
\[
 8[t^3]\sum_\lambda c_\lambda\widehat U_n(\lambda;t)
 =\frac{\Beta(n,n)^3}{8}
   \left(36(21n-8)H_{n-1}^{(4)}+\frac{100}{n^3}\right).
\]
Appendix~\ref{sec:coeff} verifies this identity for all $n$ by
comparing the coefficients of the finite sums. Summation gives
Sun's Conjecture~6.3(i) \cite[Eq.~(6.3)]{SunSeries} in the form
\begin{equation}\label{twopoles}
 \sum_{n\ge1}\frac{36(21n-8)H_{n-1}^{(4)}+100/n^3}
                   {n^3\binom{2n}{n}^3}
 =8[t^3]\sum_\lambda c_\lambda U_1(\lambda;t)
 =\frac{13}{945}\pi^6 .
\end{equation}
For the boundary evaluation set
\[
 J_{p,q}(x)=\int_0^1\frac{x\,\rho_{p,q}(u)}{1-xu}\dd u,\qquad
 x(1-x)J'_{p,q}(x)=x-\bigl(p(1-x)+q\bigr)J_{p,q}(x).
\]
The differential equation follows by expanding the denominator.
Starting with $J_{0,0}(x)=-\log(1-x)$, we obtain each successive
coefficient by integration against $\dd x/x$ and $\dd x/(1-x)$.
The method of Section~\ref{initial} applies to
\[
 U_1(\lambda;t)=\int_0^1\rho_{at,bt}(x)
 \frac{J_{ct,dt}(x)J_{et,ft}(1-x)}{x(1-x)}\dd x .
\]
For the eight directions, the $\zeta(3)^2$ terms cancel and
$[t^3]\sum_\lambda c_\lambda U_1(\lambda;t)=13\pi^6/7560$.
Appendix~\ref{sec:mzv} gives the details of this reduction
and of the two that follow.

\smallskip\noindent
\textit{Differentiation at the initial point.}
Since $h'_1=\pi^2/6-2$, differentiation of \eqref{F} gives
\[
 \begin{aligned}
 F'_1&=\int_{[0,1]^3}\frac{\log d_z}{d_y}
 \Bigl[k(y)(k(z)-1)\log P+2k(y)k(z)
       -\tfrac{\pi^2}{6}(k(y)+k(z)-1)\Bigr]\dd x\dd y\dd z\\
 &=48\zeta(3)^2-\frac{577}{7560}\pi^6 .
 \end{aligned}
\]
For \eqref{shiftF}, the differentiated series still converges
locally uniformly near $s=1$ by the beta recurrence. At $s=1$,
with $n=k+1$, the logarithmic derivative of the cubed beta factor
is $-6h_n$ and the derivative of the finite sum is $-3H_{n-1}^{(4)}$.
Eliminating this last harmonic number by \eqref{twopoles} gives
\begin{equation}\label{shiftSix}
 \begin{aligned}
 &\sum_{n\ge1}
 \frac{\bigl(18(21n-8)h_n-63\bigr)H_{n-1}^{(3)}
             +18h_n/n^2-19/n^3}{n^3\binom{2n}{n}^3}\\
 &\qquad=-\frac67F'_1-\frac{13}{3780}\pi^6
 =-\frac{288}{7}\zeta(3)^2+\frac{82}{1323}\pi^6 .
 \end{aligned}
\end{equation}

\smallskip\noindent
\textit{Weight eight.}
We now need the logarithmic integral as well. In \eqref{weighted}
take $f=\log d_z$, $\alpha=-2$ and $b=jt$ for $j=0,1,2$.
The gamma reflection formula gives
\[
 \begin{aligned}
 L_j(t)&=\frac{\sin(2\pi t)}{2\pi t}
 \left(\left.\mathcal I_1(\log d_z)\right|_{a=t}
       -\left.\mathcal I_1(\log d_z)\right|_{a=-t}\right)\\
 &=(1-jt)\int_{[0,1]^3}
 \frac{\log d_z}{d_y}
 \bigl(\rho_{-2t,t}(y)-\rho_{2t,-t}(y)\bigr)
 \rho_{-2jt,jt}(z)\dd x\dd y\dd z .
 \end{aligned}
\]
The difference of the two $y$ averages is odd under $x\mapsto1-x$,
\[
 \frac{\expect_{t,b}[R\mid x]-\expect_{-t,b}[R\mid x]}{2}
 =\frac{t(n^2-t^2)}{4n^2-t^2}(1-2x).
\]
Since $W_n(a)$ is even, integration by parts as in \eqref{logpart}
removes the logarithm. The difference now contains ordinary moments,
single poles and a double pole. Apply the preceding decomposition
to this last term and collect the tails as before.

At degree five the difference in $a$ retains only $a^5$, $a^3b^2$
and $ab^4$, so three distinct values of $j^2$ suffice. Appendix~\ref{sec:coeff} explains the choice of coefficients.

\pagebreak[3]
Write $d_\lambda$ for the coefficients in Table~2 of Appendix~\ref{sec:coeff}.
The combination
\[
 \frac1{56}[t^5]\left\{\sum_\lambda d_\lambda U_1(\lambda;t)
       +36\bigl(39L_0(t)-16L_1(t)+L_2(t)\bigr)\right\}
\]
retains only the constant term and the even-index sums of orders
$3$, $6$ and $(3,3)$. The last of these uses
\[
 2\sum_{1\le i<j<n}\frac1{i^3j^3}
 =(H_{n-1}^{(3)})^2-H_{n-1}^{(6)}.
\]
Appendices~\ref{sec:log} and~\ref{sec:coeff} give the four coefficients,
and Appendix~\ref{sec:mzv} evaluates the same combination at the boundary.
With $\zeta(5,3)=\sum_{m>k\ge1}m^{-5}k^{-3}$ this yields
\begin{equation}\label{crossEight}
 \begin{aligned}
 &\sum_{n\ge1}
 \frac{7(21n-8)\bigl(3(H_{n-1}^{(3)})^2-H_{n-1}^{(6)}\bigr)
             +42H_{n-1}^{(3)}/n^2-18/n^5}{n^3\binom{2n}{n}^3}\\
 &\qquad=-\frac{11904}{35}\zeta(5,3)
       -\frac{11904}{7}\zeta(3)\zeta(5)
       +\frac{512}{7}\pi^2\zeta(3)^2
       +\frac{454871}{3969000}\pi^8 .
 \end{aligned}
\end{equation}

\appendix
\setcounter{equation}{0}
\renewcommand{\theequation}{S\arabic{equation}}
\renewcommand{\theHequation}{supplement.\arabic{equation}}

\section{From two poles to a single tail}\label{sec:one}
Fix a direction $\lambda$ as in Section~\ref{higher} and omit it
from the subscripts. Write the three beta pairs as
\[
 (p,p',q,q',r,r')=(n,n,n,n,n,n)+t\lambda .
\]
Primes denote the second parameters. Write $\av{\cdot}$ for the
product beta average and $W_n$ for the mass of the density in $U_n$
before division by $d_y d_z$. In particular,
$U_n=W_n\av{1/(d_y d_z)}$, $\av{y}=q/(q+q')$ and $\av{z}=r/(r+r')$.
A bar denotes the reflection $(x,y,z)\mapsto(1-x,z,y)$, which
interchanges $p,p'$ and swaps the last two pairs. Write $\sw f=f+\bar f$.

\subsection{The single pole}
The average $J=\av{1/d_y}$ is independent of the last pair,
and $\bar J=\av{1/d_z}$. To obtain a difference for the single
pole, replace the last pair by
\[
 u=p+p'-q,\qquad v=q+q'-p,\qquad T=u+v=p'+q'.
\]
Let $V_n$ be the mass after this replacement and put
$\A_n=(T-1)V_n J$. Then
\begin{equation}\label{single}
 \Delta_n\A_n=V_n R_n,\qquad
 R_n=p+p'-1+\frac{vq'}{T}
       \left(1+\frac{up'}{(p+p')(q+q')}\right).
\end{equation}
Indeed, let $D$ be the density of mass $V_n$, including the gamma
factors in $\rho$. Use the vector field
\[
 \mathbf V=\frac1T\bigl(x(1-x)(v+uy),\
     y(1-y)(u+vx),\ P(Tz-v)\bigr).
\]
Direct differentiation gives
\[
 \frac1D\Div\frac{D\mathbf V}{d_y}
 =T-1+\frac{uv((1-x)(1-y)-1)+pv+qu}{T}
       -\frac{T-1-(T+1)P}{d_y}.
\]
The first two terms have average $R_n$. The shifted density is
$PD$, so integration gives \eqref{single} by the boundary estimates
of Lemma~\ref{div}.

For $Y=(1-x)y/d_y$, two simpler integrations by parts give
\begin{equation}\label{mom}
 \av{Y}=1+\frac{p+p'-1-(T-1)J}{v},\qquad
 \av{xY}=\frac{(T-1)J-(q+q'-1)}{u}-\frac{p'}{p+p'} .
\end{equation}
Use the fields $(x(1-x)y,y(1-y))$ and $(x(1-x),xy(1-y))$,
each divided by $d_y$. Their weighted divergence numerators are
$(p+p'-1)d_y+1-u-vy$ and $(q+q'-1)d_y+u(1-x)-(T-1)$.

\subsection{The double pole}
By the decomposition of $(1-P)/(d_y d_z)$ in Section~\ref{higher},
\[
 \frac{\Delta_n U_n}{W_n}
 =-1-\av{yz}+\sw\bigl(J+\av{z}\av{Y}\bigr).
\]
In \eqref{mom} use $(T-1)J=R_n+\A_{n+1}/V_n$.
The terms in $\A_n$ and $\A_{n+1}$ have different starting points.
Index their coefficients by $2n-1$ and $2n$, respectively, and set
\[
 b_{2n-1}=\frac{W_n}{(T-1)V_n},\qquad
 b_{2n}=-\frac{W_n\av{z}}{vV_n}.
\]
The ordinary moments contribute $W_nE_n$, where
\[
 E_n=-\av{(1-y)(1-z)}-\sw\left[\frac{\av{z}}v(R_n-p-p'+1)\right].
\]
This gives
\begin{equation}\label{double}
 \Delta_n U_n=W_nE_n+\sw
       \bigl(b_{2n-1}\A_n+b_{2n}\A_{n+1}\bigr).
\end{equation}
By \eqref{single}, $\A_m=\sum_{n\ge m}V_n R_n$. Thus
$b_{2m-1}$ contributes at $n$ if $m\le n$, and $b_{2m}$ if $m<n$.
Both conditions say that the index of $b$ is less than $2n$.
Summing \eqref{double} over $m$ therefore gives
\begin{equation}\label{reorder}
 U_1=\sum_{n\ge1}\widehat U_n,\qquad
 \widehat U_n=W_n E_n+
    \sw\left(V_n R_n\sum_{i=1}^{2n-1}b_i\right).
\end{equation}

The changes of order in these appendices hold uniformly on a small
closed disk about $t=0$. Indeed $P\le1/64$ and
$1/(d_y d_z)\le1/d_y+1/d_z$. The integrals at $n=1$ remain
absolutely convergent even with fixed powers of endpoint logarithms.
By the finite products in Section~\ref{higher}, the ratios of
$W_n,V_n$ to $\Beta(n,n)^3$ and their reciprocals grow at most
polynomially, since each factor is $1+O(1/i)$. The exponential
decay of the outer beta moment thus justifies summation and
coefficient extraction.

\section{The logarithmic difference at weight eight}\label{sec:log}
For $s=\pm1$ and $j=0,1,2$ take
\[
 \lambda=(0,0,-2s,s,-2j,j),\qquad a=st,\quad b=jt,\qquad
 \xi=a/n,\quad \eta=b/n .
\]
In this appendix $a,b$ denote shifts. Write $\delta$ for the value
at $s=1$ minus that at $s=-1$. Here $u=n+2a$, $v=n-a$ and $T=2n+a$.
The replacement in Appendix~\ref{sec:one} pairs the shifts in $y$
with their negatives in $z$, so $V_n$ is even in $a$. So is
$\A_n$, by \eqref{single} and
\[
 R_n=2n-1+\frac{5n(1-\xi^2)}{2(4-\xi^2)}.
\]
Their reflections depend only on $b$. The gamma reflection formula gives
\[
 M_n=(T-1)V_n\av{\frac{\log d_z}{d_y}}
     =\frac{\sin(2\pi t)}{2\pi t}\mathcal I_n(\log d_z),
 \qquad L_j(t)=\delta M_1 .
\]

\subsection{Removing the logarithm}
Use $Y=(1-x)y/d_y$ and $Z=xz/d_z$ as in Section~\ref{differenceSection}.
For the conditional mean of $R$ in Lemma~\ref{div}, take the odd
part in $a$ as in Section~\ref{higher}. Integration by parts in $x$
as in \eqref{logpart} gives its contribution
\[
 -\frac{\xi(1-\xi^2)}{4-\xi^2}\av{(1-x)Z}.
\]
For the gradient term use the same linear function $Q$ as in
Section~\ref{differenceSection}, with
\[
 \theta=\frac{v}{T},\qquad
 Q(0)=-\frac{\theta u}{n-2b},\qquad Q(1)=\frac{\theta u}{n+b}.
\]
The term $-(1-x)(y-Y)z(Q'+Q(z))$ drops out under $\delta$.
Indeed, $Q/(\theta u)$ is independent of $a$, and integrating
$z(1-z)$ in the shifted moment gives
$\theta u V_n\av{(1-x)(y-Y)}=\A_{n+1}$.
Since $\av{x}=1/2$ and $Q'\av{z}=Q(1)$, the remaining terms give
\begin{equation}\label{P}
\begin{aligned}
 \frac{\Delta_n\delta M_n}{V_n}
 =\delta\bigg\{&
   \av{\ell(x)YZ}
   +\left(\theta-\frac{\xi(1-\xi^2)}{4-\xi^2}\right)\av{(1-x)Z}\\
 &+\av{y}\av{(Q(1)-xQ(0))Z}
   +Q(1)\av{(2x-1)Y}\bigg\},
\end{aligned}
\end{equation}
where $\ell(x)=1-\theta-Q(1)+x(\theta+Q(0))$.

\subsection{The centered moment}
The identity $YZ=1/(d_y d_z)-1/d_y-1/d_z+1$ leaves only
one new moment. Centering $x$ at $1/2$ gives
\[
 \ell(x)=\ell(1/2)-\frac{\theta(a+b)}{n-2b}(2x-1).
\]
Integration by parts with the field
\[
 \frac{(x(1-x),\,xy(1-y),\,-(1-x)z(1-z))}{d_y d_z}
\]
gives exactly the required multiple
\[
 (a+b)\av{\frac{2x-1}{d_y d_z}}
     =(2n-a-1)\bar J-(2n-b-1)J .
\]
This substitution also works at $a+b=0$. For the single poles use
$\av{x/d_y}=J-1/2-\av{xY}$ and $\av{x/d_z}=1/2+\av{(1-x)Z}$,
then \eqref{mom} and its reflection.

Write $U_n=U_{n+1}+\Delta_n U_n$ and apply \eqref{double}.
Replacing $(T-1)J$ by $R_n+\A_{n+1}/V_n$ and treating $\bar J$
by reflection gives
\begin{equation}\label{logdiff}
 \Delta_n\delta M_n
 =\delta\left\{V_n\left(\kappa+F\frac{U_{n+1}}{W_n}
       +\frac{g_1}{n}\frac{\A_{n+1}}{V_n}
       +\frac{g_2}{n}\frac{\bar{\A}_{n+1}}{\bar V_n}\right)\right\}.
\end{equation}
The double pole has coefficient $F=\ell(1/2)$. The other factors
are even in $a$, so only the odd parts of their coefficients enter.
Collecting terms gives
\begin{equation}\label{profiles}
\begin{aligned}
 F&=\frac{3(\xi+\eta)(\xi-\eta-\xi\eta)}
            {(2+\xi)(1+\eta)(1-2\eta)},\\
 g_1&=\frac{\xi\bigl((8-10\eta)\xi^2+4\eta-5\bigr)}
            {(1-\xi^2)(1-4\xi^2)(2-\eta)},\\
 g_2&=\frac{\xi\bigl(6-7\eta-(3-\eta)\xi^2\bigr)}
            {(4-\xi^2)(1-\eta)(1-2\eta)},\\
 \kappa&=\frac{\xi(1-2\eta)(\xi^2-2\eta-8)}
               {2(4-\xi^2)(4-\eta^2)} .
\end{aligned}
\end{equation}
All three tails in \eqref{logdiff} start at $n+1$.

\newpage
\section{Finite coefficient calculation}\label{sec:coeff}
\subsection{Odd and even factors}
Return to $\lambda=(a,b,c,d,e,f)$. Use $-$ at odd indices
and $+$ at even indices. By the finite product in Section~\ref{higher},
\[
 W_n=\Beta(n,n)^3\prod_{i=1}^{2n-1} w_{(-1)^i}(t/i),
\qquad
 w_+(z)=w_-(z)\prod_{k=1}^6(1+2\lambda_k z),
\]
where
\[
 w_-(z)=\frac1{(1+(a+b)z)(1+(c+d)z)(1+(e+f)z)}.
\]
The factors $v_\pm$ of $V_n$ follow by replacing $(e,f)$ with
$(a+b-c,c+d-a)$. For $\bar v_\pm$ first reflect the direction
to $(b,a,e,f,c,d)$ and then make the replacement.

In \eqref{reorder} each $b_i$ selects one index. In the product
for $V_n b_i$ use $w$ before $i$, $v$ after $i$, and
$\psi_{(-1)^i}(t/i)/i$ at $i$, where
\begin{equation}\label{psi}
 \psi_-(z)=\frac{v_-(z)}{1+(e+f)z},\qquad
 \psi_+(z)=-\frac{v_+(z)(1+2ez)}
              {(1+2(c+d-a)z)(1+(e+f)z)} .
\end{equation}
Indeed, for $i=2m-1$ the ratio $W_m/V_m$ includes index $i$,
and the factor $1+(b+d)t/i$ cancels against $(T-1)/i$ at $n=m$.
For $i=2m$ the ratio stops at $i-1$. The second formula follows
from $b_{2m}$ in Appendix~\ref{sec:one}, with $\av{z}=(m+et)/(2m+(e+f)t)$.
Reflection gives the other term.

\subsection{One ordered product}
The four rows below correspond to the logarithmic integral, the
double pole and the two single poles. At a fixed index $i$ write
$z=t/i$ and suppress the parity signs on the entries. Set
\[
 \mathcal T_\pm(z)=
 \begin{pmatrix}
 v&Fw&2z g_1 v&2z g_2\bar v\\
 0&w&z\psi&z\bar\psi\\
 0&0&v&0\\
 0&0&0&\bar v
 \end{pmatrix},
 \qquad
 \mathbf c_n(t)=
 \begin{pmatrix}t\kappa\\tE_n\\R_n\\\bar R_n\end{pmatrix}.
\]
Only the directions of Appendix~\ref{sec:log} require the first row
and first column.
At $i=2m$ evaluate $F,g_1,g_2$ in \eqref{profiles} at
$(\xi,\eta)=(2sz,2jz)$. At odd indices set all three to zero.
In the column evaluate $\kappa$ at $(st/n,jt/n)$.

Consider the product in increasing order of $i$,
\[
 \Beta(n,n)^3
 \left(\prod_{i=1}^{2n-1}\mathcal T_{(-1)^i}(t/i)\right)\mathbf c_n(t).
\]
Its second component is $t\widehat U_n$ by \eqref{reorder}.
Indeed, staying in the second row gives $tW_nE_n$, and entering
a single pole at $i$ inserts $z\psi=t\psi/i$ or its reflection.
For the first row, each tail in \eqref{logdiff} starts at $m+1$,
so the new factors begin at $i=2m$. Here $2z=t/m$, as required
for the two single poles. Thus the first component, summed over
$n$ and differenced in $s$, gives $tL_j(t)$.

\subsection{Reading off the coefficients}
We compare the finite sums formally, without assuming independence.
In each word a positive letter selects an even index and a negative
letter an odd one. Thus $S_n(4)=H_{n-1}^{(4)}/16$, and in general
\[
 S_n(i_1,\ldots,i_l)=
 \sum_{\substack{1\le r_1<\cdots<r_l<2n\\
          (-1)^{r_k}=\operatorname{sgn}(i_k)}}
       \prod_{k=1}^l r_k^{-|i_k|},\qquad S_n(\varnothing)=1 .
\]
Starting with the unit row for the desired component, multiply
on the right by $[z^{|i|}]\mathcal T_{\operatorname{sgn}(i)}(z)$
for each letter $i$. Unselected indices give $\mathcal T_\pm(0)=I$.
For a word of weight $h=\sum_k|i_k|$ with resulting row $\mathbf a$,
the coefficient at degree $d=3$ or $5$, apart from $\Beta(n,n)^3$, is
\[
 [t^{d+1-h}]\,\mathbf a\,\mathbf c_n(t).
\]
The shift by one accounts for the common factor $t$ in the product.

For $h\le d$ record this coefficient at $n=1/2$ and restore the
factor $(2n)^{h-d}$. Indeed, $\kappa,E_n$ and $(R_n+1)/(2n)$
depend only on $t/(2n)$, and the same holds after reflection.
For $h=d+1$ record $a_3+a_4$ and restore $(21n-8)/8$, the common
value of $R_n,\bar R_n$ at $t=0$. Larger weights do not contribute.

Use the two combinations
\[
 \begin{aligned}
 C_6&=\sum_\lambda c_\lambda U_1(\lambda;t),\\
 C_8&=\sum_\lambda d_\lambda U_1(\lambda;t)+
             36\bigl(39L_0(t)-16L_1(t)+L_2(t)\bigr).
 \end{aligned}
\]
The only nonzero entries, with the factors above removed, are
\begin{equation}\label{output}
\begin{array}{c|rr}
 [t^3]C_6 & \varnothing & 4\\ \hline
  &25/2&72
\end{array}
\qquad
\begin{array}{c|rrrr}
 [t^5]C_8 & \varnothing & 3 & 6 & (3,3)\\ \hline
  &-4032 & 9408 & 50176 & 150528
\end{array}
\end{equation}
For $i>0$ we have $S_n(i)=2^{-i}H_{n-1}^{(i)}$. The last column uses
\[
 S_n(3,3)=\frac1{64}\sum_{1\le r<s<n}\frac1{r^3s^3}
     =\frac{(H_{n-1}^{(3)})^2-H_{n-1}^{(6)}}{128}.
\]
Restoring the factors in $8[t^3]C_6$ and $[t^5]C_8/56$ now gives
\eqref{twopoles} and \eqref{crossEight}, respectively.

To verify \eqref{output}, start with the empty word. For
$h=1,\ldots,d+1$, append $\pm i$ to each word of weight $h-i$
for $1\le i\le h$. This gives $3^{d+1}$ rows in all.
The function \textit{column} in \textit{anc/elimination.py} computes
them over the rationals. With the logarithmic terms on the right,
the two systems have sizes $81\times8$ and $729\times36$ and ranks
$8$ and $36$. Row reduction recovers Tables~1 and~2 from the target
columns in \eqref{output}. Substituting the coefficients in
\textit{anc/directions.csv} checks every row, including the zeros.

Adjoining $L_0,L_1$ to the columns of Table~2 gives rank $38$.
Fixing the coefficient of $L_2$ at $36$ keeps the denominators
small and gives $1404$ and $-576$ for $L_0,L_1$, respectively.
The program also checks solvability when this coefficient is zero.

\begin{center}
\renewcommand{\arraystretch}{1.1}
\textbf{Table 1.} The cubic combination.
\par\nobreak\smallskip\nobreak
$\begin{array}{@{}cr@{\qquad\qquad}cr@{}}
  \lambda & c_\lambda & \lambda & c_\lambda\\ \hline
  (-1,0,0,0,1,0)&-8 & (-1,-1,1,0,1,0)&2\\
  (-1,0,1,0,0,0)&-2 & (-1,0,1,0,-1,1)&3\\
  (0,0,-1,0,0,1)&-8 & (-1,0,1,0,1,-1)&-1\\
  (-1,-1,0,0,1,1)&-1 & (-1,1,0,0,-1,1)&5
\end{array}$
\end{center}

\begin{center}
\renewcommand{\arraystretch}{1.1}
\textbf{Table 2.} The quintic combination. Coefficients are listed as $21d_\lambda$.
\par\nobreak\smallskip\nobreak
$\begin{array}{@{}cr@{\qquad}cr@{\qquad}cr@{}}
 \lambda&21d_\lambda & \lambda&21d_\lambda & \lambda&21d_\lambda\\ \hline
  (-2,-1,0,0,1,2)&-6460 & (-1,-1,1,-1,1,1)&17532 & (-1,0,1,-1,0,1)&5928\\
  (-2,-1,1,0,0,2)&1854 & (-1,-1,1,0,1,0)&-127192 & (-1,0,1,-1,1,0)&-50432\\
  (-2,-1,1,0,2,0)&21048 & (-1,0,-1,0,1,1)&37912 & (-1,0,1,0,-1,1)&315432\\
  (-2,-1,2,1,0,0)&-736 & (-1,0,-1,0,2,0)&8932 & (-1,0,1,0,0,0)&110700\\
  (-2,0,-1,2,1,0)&2348 & (-1,0,-1,1,0,1)&126296 & (-1,0,1,0,1,-1)&-13032\\
  (-2,0,0,-1,1,2)&9141 & (-1,0,-1,1,1,0)&-76380 & (-1,0,1,1,-1,0)&11876\\
  (-2,0,0,1,-1,2)&-32809 & (-1,0,-1,2,0,0)&-11948 & (-1,0,1,1,0,-1)&10424\\
  (-2,0,0,1,0,1)&22428 & (-1,0,0,-1,1,1)&-82888 & (-1,0,2,0,-1,0)&-27948\\
  (-2,0,1,0,1,0)&-13574 & (-1,0,0,0,-1,2)&159832 & (-1,1,-1,0,0,1)&-165132\\
  (-1,-1,0,0,0,2)&8316 & (-1,0,0,0,0,1)&-333288 & (0,0,-1,0,0,1)&-156542\\
  (-1,-1,0,1,0,1)&63274 & (-1,0,0,0,1,0)&-347978 & (0,0,-1,1,-1,1)&-50328\\
  (-1,-1,0,1,1,0)&-55404 & (-1,0,0,1,0,0)&-307012 & (0,0,-1,1,0,0)&379440
\end{array}$
\end{center}

\newpage
\section{Boundary values}\label{sec:mzv}
\subsection{One-variable kernels}
Put $\omega_0=\dd x/x$ and $\omega_1=\dd x/(1-x)$.
The differential equation in Section~\ref{higher} gives the
constant term $\int_0^x\omega_1$ of $J_{ct,dt}(x)$. Integrate each
coefficient against $-(c+d)\omega_0-d\omega_1$ from $0$ to $x$
to obtain the next one.
For the logarithmic factor use
\begin{equation}\label{logkernel}
\begin{aligned}
 &(1+p+q)\int_0^1\rho_{p,q}(v)\log(1-xv)\dd v\\
 &\qquad=\frac{J_{p,q}(x)}x-\frac1{1+p+q}+\log(1-x)
           +q\int_0^x J_{p,q}(u)\frac{\dd u}{u(1-u)} .
\end{aligned}
\end{equation}
Both sides vanish at zero. Their derivatives are
$1/x-(1+p+q)J_{p,q}(x)/x^2$, proving the formula.
In $L_j$ the prefactor $1-jt$ is exactly the one on the left
of \eqref{logkernel}. The $y$ integral contributes $J_{ct,dt}(x)/x$
in both types of boundary integral.

For the normalization in $\rho_{at,bt}$ use
\[
 \log\frac{\Gamma(1+(a+b)t)}{\Gamma(1+at)\Gamma(1+bt)}
 =\sum_{i\ge2}\frac{(-1)^i\zeta(i)}i
    \bigl((a+b)^i-a^i-b^i\bigr)t^i .
\]
In $U_1$ this factor comes from the $x$ integral. For ordinary
powers in $y,z$, remove the corresponding gamma factors from both
kernels and divide the right side of \eqref{logkernel} by $1+(e+f)t$.

\subsection{The differentiated integral}
In the formula for $F'_1$ in Section~\ref{higher}, the three
logarithms are derivatives of ordinary powers in the directions
\[
\begin{array}{c|c}
 \log P &(1,1,1,1,1,1)\\
 k(y)&(0,0,-2,1,0,0)\\
 k(z)&(0,0,0,0,-2,1)
\end{array}
\]
For a product of $m$ of these factors, take the coefficient of
$t^m$ along the sum of the corresponding directions. Apply
inclusion and exclusion over their subsets, with sign $(-1)^{m-|S|}$
for the subset $S$. Only the term using each factor once survives.
For example, $k(y)k(z)$ gives the quadratic coefficient in the sum
of the last two directions minus the two individual coefficients.

\subsection{Word reduction}
A binary word denotes an iterated integral over increasing
variables, with letters $0,1$ standing for $\omega_0,\omega_1$.
In particular
\[
 1\,0^{s_l-1}\cdots1\,0^{s_1-1}
 \quad\longleftrightarrow\quad
 \zeta(s_1,\ldots,s_l)=
 \sum_{m_1>\cdots>m_l\ge1}\prod_{\nu=1}^l m_\nu^{-s_\nu}
 \qquad(s_1\ge2).
\]
This follows by geometric expansion of $\omega_1$.
To integrate a product of a word $u$ at $x$ and a word $v$ at
$1-x$ against $\omega_i(x)$, form $u\,i\,v^\vee$, where $v^\vee$
reverses the order and exchanges $0$ and $1$. Indeed reflection
takes the second simplex onto the interval $(x,1)$.
The factors $\log^i(1-x)/i!$ and $\log^j x/j!$ contribute
$(-1)^i1^i$ on the left and $(-1)^j1^j$ before reflection on the
right, respectively. Shuffle each with the word on its side.

In \eqref{onevar} the term of weight three vanishes by duality.
Writing binary words in bold, the two remaining integrals are
\[
 2(\mathbf{10}-\mathbf{11})\,\mathbf{0}\,\mathbf{10},\qquad
 (\mathbf{10}-\mathbf{11})\,\mathbf{1}\,(\mathbf{10}-\mathbf{00}).
\]
Their coordinates in $\zeta(5),\pi^2\zeta(3)$ are $(20,-5/3)$
and $(11,-1)$, respectively.

\subsection{Relations and output}
The program \textit{anc/boundary.py} uses three elementary relations. Reflection
gives equality of a word and its dual. Partitioning a product of
simplices by the order of the variables gives the shuffle product.
Ordering the two decreasing index sets in a product of sums gives
the stuffle product, adding the two exponents at a tie.
Equate these two products for all pairs of convergent words.
Also use Euler's identity
\[
 \sum_{i=2}^{m-1}\zeta(i,m-i)=\zeta(m),\qquad m\ge3.
\]
Indeed, for $a>b$ the corresponding finite sum is
$(1/(ab^{m-2})-1/a^{m-1})/(a-b)$. Summing the first term over
$a>b$ gives $H_b/b^{m-1}$, and summing the second over $b<a$
gives $H_{a-1}/a^{m-1}$. Both series converge and their difference
is $\zeta(m)$.

Include products of these relations with lower-weight convergent
words, expanded by stuffle. Rational row reduction gives
\[
 \begin{array}{c|rrrrrrr}
  \text{weight}&2&3&4&5&6&7&8\\ \hline
  \text{convergent words}&1&2&4&8&16&32&64\\
  \text{rank of relations}&0&1&3&6&14&29&60
 \end{array}
\]
The coordinates below use $\pi^2=6\zeta(2)$.
Only spanning by the indicated constants is needed.
The calculation at weight six gives
\[
 [t^3]C_6=\frac{13}{7560}\pi^6,\qquad
 F'_1=48\zeta(3)^2-\frac{577}{7560}\pi^6 .
\]
The right side of \eqref{shiftSix} follows from
$-6F'_1/7-2[t^3]C_6$.

At weight eight the two contributions to $[t^5]C_8$ before their
combination are as follows. Each entry is the coefficient of its
column heading.
\[
 \begin{array}{c|rrrr}
   &\zeta(5,3)&\zeta(3)\zeta(5)&\pi^2\zeta(3)^2&\pi^8\\ \hline
 [t^5]\sum d_\lambda U_1&-9696/5&119904&-4976&-583117/70875\\
 {}[t^5](39L_0-16L_1+L_2)&-2376/5&-5976&252&1373/3375
 \end{array}
\]
Inserting these rows into $C_8$ gives
\[
 \frac1{56}[t^5]C_8=-\frac{11904}{35}\zeta(5,3)
 -\frac{11904}{7}\zeta(3)\zeta(5)
 +\frac{512}{7}\pi^2\zeta(3)^2+\frac{454871}{3969000}\pi^8 .
\]
Together with \eqref{output}, this completes the proof of \eqref{crossEight}.

\let\sectionname\empty
\section*{Verification files}
From the root of the unpacked source archive, run
\textit{python anc/verify.py} with Python 3.10 or later.
The script checks the finite sums and boundary values with exact
rational arithmetic in the standard library. It follows the
conventions of Au's \emph{MultipleZetaValues}~\cite{AuPackage}.
The optional script \textit{anc/local\_identities.py} uses SymPy
to check the algebra in Appendices~\ref{sec:one} and~\ref{sec:log}.
The proof of Theorem~\ref{main} is independent of these higher-weight
calculations.

\section*{Use of generative artificial intelligence}
OpenAI's GPT-6 assisted with the derivations, writing and
verification programs. SymPy was used to check rational identities
and mpmath for independent numerical checks.

\end{document}